\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\fn}[1]{\texttt{\small #1}}
\title{A finite Hodge decomposition on a weighted periodic cubic lattice\\\large Exact, coexact, and three harmonic edge modes}
\author{Greg D. Partin\\Emergent Physics Lab\\\small \href{https://orcid.org/0009-0004-0327-6528}{ORCID 0009-0004-0327-6528}}
\date{January 4, 2027 --- Version 1.0}
\begin{document}
\maketitle
\begin{abstract}
We construct a finite real edge-cochain complex on the fixed weighted periodic cubic geometry supplied by a reciprocal two-field action. Independent forward face-bond copies represent weight two; each forward diagonal bond represents weight one. The edge gradient is the native indexed site difference, and its Euclidean adjoint is the signed sitewise divergence. A specified family of rectangle, duplicate-edge digon, and signed triangle rows defines a geometric curl. Every gradient has zero curl. Finite-dimensional projection then gives a unique pairwise orthogonal exact, coexact, and harmonic decomposition of every edge cochain. The essential geometric result is that every closed and divergence-free field equals a constant covector evaluated on the native bond displacements. Thus the finite harmonic space has real dimension exactly three for every positive integer side length, including boxes with coincident periodic endpoints. A global sum along parallel axial bonds reads each harmonic coefficient and vanishes on gradients. The statements are formalized in Lean 4 and accepted in LeanPool. The choice of closure rows is explicit, not proved to be uniquely selected by the action; no physical Maxwell dynamics, nonlinear evolution, or continuum convergence is claimed.
\end{abstract}
\section{Geometry and claim boundary}
Let $L\geq1$ be a positive integer and $V=(\Z/L\Z)^3$, with $N=L^3$. The fixed spatial geometry (called C19 in the source) has six directed axial offsets of weight two and twelve directed diagonal offsets of weight one, with a central reference site. Choose one orientation per opposite pair, with two distinct labels for each of the three positive axial directions and one label for each of six diagonal directions. The edge index is $E=V\times\{0,\ldots,11\}$. Write $s_d\in\Z^3$ for the signed offset of label $d$, reduced modulo $L$ when adding to $x\in V$. Its tail is $x$ and head $x+s_d$. Coincident heads and tails are permitted, and labels are never identified. This is the same literal indexed network as the earlier Kirchhoff proof \cite{kirchhoff,core}.

Use real vertex, edge, and face cochains, with their ordinary finite Euclidean inner products. The edge gradient $G:\R^V\to\R^E$ is
\begin{equation}
 (Gu)(x,d)=u(x+s_d)-u(x).
\end{equation}
Its adjoint $D=G^*$ is, using the sign convention in the implementation,
\begin{equation}
 (Dh)(x)=\sum_{d=0}^{11}\{h(x-s_d,d)-h(x,d)\}.
\end{equation}
In particular $DG$ equals the positive native scalar difference $\sum_{s}w_s[u(x)-u(x+s)]$, where the directed axial and diagonal weights are those above. Exact connectedness implies $Gu=0$ only for constant $u$. These identities use native bond labels, not a separate simple graph or an assumed continuum differential operator. The cochains are mathematical functions on the indexed graph, not new dynamical fields in the action.

\section{The actual geometric closure rows}
Write $e_j$ for the positive coordinate step and $a_j,b_j$ for its first and second axial labels. Three kinds of rows define a linear map $C:\R^E\to\R^F$. Here $F$ contains the rectangle, digon and triangle labels at all vertices, whether or not rows become redundant in small boxes.

For each $x,j,d$ the rectangle row is
\begin{equation}
 R_{x,j,d}(h)=h(x+e_j,d)-h(x,d)-h(x+s_d,a_j)+h(x,a_j).
\end{equation}
For each $x,j$ the digon row is
\begin{equation}
 B_{x,j}(h)=h(x,b_j)-h(x,a_j).
\end{equation}
Each diagonal $d$ has a signed offset $s_d=-e_i+\sigma e_j$ ($i<j$, $\sigma=\pm1$). The corresponding triangle compares its bond integral with the signed two-step axial path:
\begin{equation}
 T_{x,d}(h)=h(x,d)+h(x-e_i,a_i)+
 \begin{cases}
 h(x-e_i-e_j,a_j),&\sigma=-1,\\
 -h(x-e_i,a_j),&\sigma=+1.
 \end{cases}
\end{equation}
The diagonal sign convention is the actual one in the source. No physical surface orientation is inferred. Substitution of $Gu$ telescopes each row: translations commute for rectangles, copies have the same endpoints for digons, and the two axial legs have the diagonal endpoint for triangles. In Lean this is established separately for all three row families and combined in \fn{curl\_gradient\_zero}, or $CG=0$. The formula holds for every $u$ and every positive $L$. Consequently $\operatorname{ran}G\subseteq\ker C$ is a proved compatibility identity of this complex, not an assumption in the decomposition theorem.

\section{Orthogonal Hodge decomposition}
Use the Euclidean adjoints and define
\begin{equation}
 \mathcal E=\operatorname{ran}G,\qquad
 \mathcal K=\operatorname{ran}C^*,\qquad
 \mathcal H=\ker D\cap\ker C.
\end{equation}
The exact, coexact and harmonic spaces are these specified subspaces of $\R^E$. Generic finite-dimensional adjoint and projection facts come from Mathlib \cite{mathlib}. In particular $\mathcal E^\perp=\ker D$ and $\mathcal K^\perp=\ker C$. The explicit identity $CG=0$ gives orthogonality of $\mathcal E$ and $\mathcal K$, while $\mathcal H=\mathcal E^\perp\cap\mathcal K^\perp$. Let $P_{\mathcal E}$ and $P_{\mathcal K}$ denote their respective orthogonal projections. For any $h\in\R^E$, the native implementation uses
\begin{equation}
 g=P_{\mathcal E}h,\qquad k=P_{\mathcal K}h,\qquad r=h-g-k.
\end{equation}
Then $r\in\mathcal H$ and the identity $h=g+k+r$ holds. In the accepted source, \fn{hodge\_sum} gives existence and \fn{hodge\_unique} states that every decomposition with these three memberships agrees component by component. The implementation also establishes pairwise inner-product orthogonality and \fn{hodge\_energy}, the squared Euclidean norm identity
\begin{equation}
 \|h\|^2=\|g\|^2+\|k\|^2+\|r\|^2.
\end{equation}
The result does not require arbitrary face potentials themselves to be unique. Nor does it assert that this squared norm is the complete physical field energy. If $Ch=0$, the coexact part vanishes; if $Dh=0$, the exact part vanishes. The harmonic projection is unchanged by addition of an exact gradient or a member of the coexact range. These supporting identities clarify the role of the three components without invoking a time evolution.

\section{The three harmonic degrees of freedom}
A generic orthogonal decomposition does not establish the dimension of $\mathcal H$. This depends on the actual closure rows and periodic geometry. For $a\in\R^3$, define a constant covector by evaluation on the signed native displacement,
\begin{equation}
 q_a(x,d)=s_d\cdot a.
\end{equation}
Every such cochain has $Dq_a=0$ by translation independence, and $Cq_a=0$ by the rectangle, digon and triangle formulas. Its value along the positive axial label $a_j$ is the $j$th coordinate of $a$ (the label and coefficient have distinct roles).

Conversely, suppose $Ch=0$ and $Dh=0$. Put $u_j(x)=h(x,a_j)$ and let $S_j$ be translation of all cochain entries by $e_j$. The rectangle equations give precisely
\begin{equation}
 S_jh-h=Gu_j.
\end{equation}
The sitewise divergence commutes with this translation, so $DGu_j=0$. Since $D=G^*$, the adjoint kernel identity (equivalently $\langle u_j,DGu_j\rangle=\|Gu_j\|^2$) gives $Gu_j=0$. Connectedness forces $u_j$ to be independent of the vertex. Set $a_j^{\rm coeff}=h(0,a_j)$. The closed digons identify the duplicate face values, and the closed triangles force each diagonal value to be the signed sum of the two constant axial values. Thus $h=q_a$ for $a=(a_j^{\rm coeff})_{j=0}^2$. This is \fn{harmonic\_eq\_constantCovector}. No topological dimension was inserted into the definition of $\mathcal H$.

The map $a\mapsto q_a$ is linear and injective by axial evaluation, and the converse gives surjectivity onto $\mathcal H$. The Lean linear equivalence with $\R^3$ establishes \fn{harmonic\_finrank}, namely $\dim_\R\mathcal H=3$. All results retain $L>0$; even $L=1$ is admitted, with indexed loops rather than an empty simple-graph edge set. This is a model-specific periodic classification, not a count of electromagnetic polarizations.

\section{A global static reading}
For the first axial label in direction $j$ define
\begin{equation}
 W_j(h)=\sum_{x\in V}h(x,a_j).
\end{equation}
Periodic reindexing of the site sum yields $W_j(Gu)=0$ for every $u$. The theorem \fn{axisParallelSum\_gradient} certifies this identity. If $h=q_a$ then $W_j(q_a)=N a_j^{\rm coeff}$, or equivalently $W_j(h)/N=h(0,a_j)$ for harmonic $h$. The same reading applies directly to the harmonic projection of any input $h$. This is a static global parallel-bond sum, not a claim that the reading of an arbitrary full field necessarily equals that of its harmonic part. It is not a quantized physical flux.

\section{Formal verification and reproducibility}
The owner source is the immutable commit \href{https://github.com/gpartin/LeanHodgeDecompositionDerivation/tree/469dd9454c2427c2134a7f862b837ad12703cfa8}{\fn{469dd945}} \cite{owner}. The Lean toolchain is 4.37.0; exact C19Core, Kirchhoff and Mathlib commits are given in the tracked manifest. The independent hosted \href{https://github.com/gpartin/LeanHodgeDecompositionDerivation/actions/runs/53644584029}{owner workflow} completed successfully, building the full pinned project and checking that the tracked dependency files did not change. The accepted LeanPool PR \href{https://github.com/LeanPool/lean-pool/pull/1895}{\#1895} merged on January 4, 2027 at \href{https://github.com/LeanPool/lean-pool/commit/777e0329ae4a8a60303c9a01241910b0eb560995}{\fn{777e0329}}. Its accepted formalization manifest records zero sorrys and six main results \cite{pool}. The six substantive proof modules are distinct from the generated import and challenge/submission scaffolding. The accepted port retains the headline statements, uses the accepted Kirchhoff provider directly, and simplifies unused side-length assumptions on some auxiliary closure routines; the main theorem in this manuscript retains the common positive-side-length hypothesis.

\begin{center}
\begin{tabular}{ll}
\toprule
Module & Main mathematical certificates\\
\midrule
Geometry & Actual gradient, divergence, scalar difference\\
Closure & Three row families, $CG=0$, axial shift identity\\
Decomposition & Orthogonal existence, uniqueness, squared norm\\
HarmonicModes & Constant covector classification\\
HarmonicLinear & Three-dimensional linear equivalence\\
WindingReadout & Global axial sum, zero gradient sum\\
\bottomrule
\end{tabular}
\end{center}

To reproduce the owner build, check out the exact owner commit and use the tracked toolchain and manifest. Execute:\par\smallskip\noindent\fn{lake build LeanHodgeDecompositionDerivation}\par\smallskip The tested owner and accepted source are both linked above; readers can inspect the exact declarations, including all side-length and membership hypotheses. No additional local compilation is asserted for this manuscript.

\section{Discussion and limitations}
The constructive geometric compatibility and harmonic classification specialize standard Hodge and finite-dimensional linear algebra to the literal weighted periodic bond index. The native action fixes the graph and bond multiplicities, but the choice of rectangle, digon and triangle rows is specified explicitly. This does not prove that the action uniquely selects that closure family. A finite edge-space decomposition is neither the continuum vector-calculus theorem on general domains nor a nonlinear solution or dynamical field equation. There is no claim of Maxwell dynamics, physical motion, physical flux, particles, empirical data, or convergence as the lattice spacing tends to zero. The fixed-frequency Helmholtz equation is a different result. These boundaries are integral to the theorem statement.

\section*{Acknowledgments and source attribution}
The author thanks the LeanPool maintainers and reviewers for formal-source review, integration, and reproducibility checks, including reviewer Vasily Ilin (\fn{Vilin97}) for technical review and the exact correction to the formalization manifest in \href{https://github.com/LeanPool/lean-pool/commit/476edb00ce22bed5ca7726a37e55aabaaf44e213}{commit 476edb00}. That correction records the three additional already-reviewed declarations \fn{curl\_gradient\_zero}, \fn{hodge\_unique}, and \fn{axisParallelSum\_gradient}; it is a metadata correction, not authorship of the underlying proofs. The accepted Kirchhoff indexed network from PR \#1886 is reused, including its documented generic matrix-tree provider attribution to S\'ebastien Sergenton. Generic finite-dimensional adjoints, projections, and linear equivalence are supplied by Mathlib; prior provider work is not claimed as new. Formal verification concerns mathematical statements under their stated hypotheses; it does not constitute journal peer review, experimental validation, or endorsement of the physical model.

\textbf{AI assistance:} ChatGPT and Codex assisted in mathematical exploration, Lean proof writing, port preparation, and manuscript drafting under the author's direction. The author takes responsibility for the stated claims and scope.

\textbf{Licensing:} This preprint is provided under Creative Commons Attribution-NonCommercial-NoDerivatives 4.0 International. The original owner Lean source is MIT licensed; the accepted LeanPool module headers use Apache-2.0. Source licenses and inherited provider notices are separate from the manuscript license and remain as documented in their repositories.

\end{document}